\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Three witnesses for rationality},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Three witnesses for rationality}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How many witnesses does one need to recognise rational elements in a totally real extension?
When a suitable inverted prime has a unique extension, three witnesses suffice simultaneously for any finite tuple.
We use two ordinates on a norm-one conic to encode the tuple and force its entries to be rational by a height estimate.
A ternary quadratic form then gives a definition of ordinary integers with five witnesses.
With a five-variable representation over rational localisations as input, the same construction gives seven witnesses for computably enumerable sets.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

An equation over a rational localisation can acquire
new solutions after passage to a larger field.
To transfer a representation one needs a way of
recognising the original elements in that field.
Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
give Diophantine representations over the integers.
Sun and Xie~\cite{SX} address the witness count over
the integers. Earlier work on complementary sets of
inverted primes uses elliptic points~\cite{EES}.
Here we use a rational conic and a single prime above
which its defining quadratic algebra splits.

\begin{definition}\label{def:circles71}
Let \(K\) be a totally real algebraic extension of \(\Q\), possibly
infinite and not necessarily normal. Put
\[
       R_S=\Z[S^{-1}],\qquad
       A_S(K)=\bigcup_{k\subseteq K,\ [k:\Q]<\infty}
                       \mathcal O_k[S^{-1}]
\]
for a set \(S\) of rational primes. First take \(S\) finite and
nonempty. Fix \(p_0\in S\), an integer \(D>0\) and an odd prime
\(\ell>8\). Assume the following for every finite subfield \(k\)
of \(K\).
\begin{enumerate}
\item The number \(-D\) is a square in \(\Q_{p_0}\), and
\(p_0\) has exactly one prime in \(k\).
\item For each other \(p\in S\) either \(-D\) is a square in
\(\Q_p\) and \(p\) has just one prime in \(k\), or \(-D\)
is a nonsquare in \(k_{\mathfrak p}\) at every prime
\(\mathfrak p\) over \(p\).
\item The ramification indices over \(S\) are prime to
\(\ell\).
\end{enumerate}
The last condition will only be used in height estimates.
\end{definition}

\begin{restated}{th:fields71}
Under these conditions one can construct the following integer
polynomials uniformly in \(K\), using the displayed arithmetic
data.
\begin{enumerate}
\item For each \(m\ge1\), a polynomial with \(m\) free arguments
and three witnesses defines \(R_S^m\) in \(A_S(K)^m\).
Whenever the arguments belong to \(R_S^m\), witnesses in
\(R_S\) suffice.
\item For each \(m\ge1\), a polynomial with \(m\) free arguments
and five witnesses defines \(\Z^m\) over every ring
\[
              \Z[1/p_0]\subseteq R\subseteq A_S(K).
\]
\item For every computably enumerable set \(\mathcal A\subseteq
\mathbb N\), there is a polynomial \(W(e,\mathbf y)\) with seven
witnesses such that at every \(e\in\mathbb N\)
\[
       e\in\mathcal A\quad\Longleftrightarrow\quad
             \exists\mathbf y\in R^7\quad W(e,\mathbf y)=0
\]
over every such \(R\).
\end{enumerate}
In all three parts, at ordinary integer arguments every positive
instance admits witnesses in \(\Z[1/p_0]\).
Moreover, in the indicated domains every solution in each
part has all its coordinates in \(R_S\). In part (iii),
at \(e\in\mathbb N\) the first four witness coordinates
are ordinary integers.
\end{restated}

The last assertion about enumerable sets takes as input
\cite[Theorem 315.3]{Full56}. For a given finite set
\(S\) this gives an equation in five unknowns over \(R_S\)
for each enumerable set, with only ordinary integral
solutions at integer inputs. The results on rational
elements and ordinary integers are independent of this
input.

For example take \(S=\{5\}\), \(D=1\) and \(\ell=11\).
The point \((3+4\sqrt{-1})/5\) has cube
\((-117+44\sqrt{-1})/125\). Its ordinate is divisible
by eleven in \(\Z[1/5]\). Figure~\ref{fig:circle71}
records how taking a second power with odd multiplier
will encode the digits of a tuple.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.6em,row sep=1.9em]
 {\lambda^n}\arrow[r,"{\mathrm{ordinate}}"]&
 {Y_n}\arrow[r,"{\mathrm{square}}"]&{H}\\
 {\lambda^{nj}}\arrow[r,"{\mathrm{ordinate}}"]&
 {Y_{nj}}\arrow[r,"{\mathrm{divide\ by}\ Y_n}"]&{b}
\end{tikzcd}
\caption{The first ordinate supplies the base \(H=Y_n^2\).
The quotient \(b\) records successive powers of this base.}
\label{fig:circle71}
\end{figure}

\section[Three coordinates in totally real extensions]{Three auxiliary coordinates when a prime has only one extension}
\label{sec:fields71}

An inverted prime can supply the two coordinates of a rational
circle point with arbitrarily deep congruences. The advantage over
the elliptic construction of Section~388 of~\cite{Full56} is that
the ordinates themselves have allowed denominators. We will use
three witnesses for simultaneous descent to the rational subring.
A separate application gives five witnesses for simultaneous
membership in \(\Z\). For undecidability we obtain seven unknowns.
These statements require an inverted prime, and hence do not
decrease the count over the ring of algebraic integers.

\begin{theorem}\label{th:fields71}
Under these conditions one can construct the following integer
polynomials uniformly in \(K\), using the displayed arithmetic
data.
\begin{enumerate}
\item For each \(m\ge1\), a polynomial with \(m\) free arguments
and three witnesses defines \(R_S^m\) in \(A_S(K)^m\).
Whenever the arguments belong to \(R_S^m\), witnesses in
\(R_S\) suffice.
\item For each \(m\ge1\), a polynomial with \(m\) free arguments
and five witnesses defines \(\Z^m\) over every ring
\[
              \Z[1/p_0]\subseteq R\subseteq A_S(K).
\]
\item For every computably enumerable set \(\mathcal A\subseteq
\mathbb N\), there is a polynomial \(W(e,\mathbf y)\) with seven
witnesses such that at every \(e\in\mathbb N\)
\[
       e\in\mathcal A\quad\Longleftrightarrow\quad
             \exists\mathbf y\in R^7\quad W(e,\mathbf y)=0
\]
over every such \(R\).
\end{enumerate}
In all three parts, at ordinary integer arguments every positive
instance admits witnesses in \(\Z[1/p_0]\).
Moreover, in the indicated domains every solution in each
part has all its coordinates in \(R_S\). In part (iii),
at \(e\in\mathbb N\) the first four witness coordinates
are ordinary integers.
\end{theorem}

Only part (iii) uses Theorem~315.3 of~\cite{Full56}.
The first two require no small-variable representation theorem
for enumerable sets and no conjectural height inequality.

\begin{corollary}\label{cor:towers71}
Theorem~\ref{th:fields71} applies to the entire cyclotomic
\(\Z_3\)-extension of \(\Q\) if \(S\) contains \(3\) or a prime
\(p_0\not\equiv\pm1\bmod9\) different from \(3\). It applies
to the entire cyclotomic \(\Z_2\)-extension if \(S\) contains
\(2\) or a prime \(p_0\equiv3,5\bmod8\).
\end{corollary}
\begin{proof}
Take one of the indicated primes for \(p_0\). In each tower
the defining prime is totally ramified. Any other indicated
prime is inert in every layer. In the first case this follows
from \(v_3(p_0^2-1)=1\) and successive cubing. In the second
it follows from \(v_2(p_0^2-1)=3\) and successive squaring,
using the action modulo sign on the roots of unity.

In the first tower prescribe a square unit for \(-D\) at
\(p_0\) and \(v_p(D)=1\) at all other \(p\in S\). These
orders stay odd in all completions. In the second tower
prescribe a square unit at \(p_0\) and also at two if
\(2\in S\), and order one at each remaining prime.
At two prescribe \(-D\equiv1\bmod8\). The other primes
in the second tower are unramified. All the prescriptions
can be met by positive \(D\) by the Chinese remainder
theorem, and in each case one can take \(\ell=11\).
\end{proof}

The same polynomials with \(S=\{5\}\), \(D=1\) and
\(\ell=11\) apply to both towers. They apply also to every
totally real number field in which five is inert, without a
degree bound or a normality condition. Such fields occur in
each degree \(n\). Choose a monic irreducible polynomial
of degree \(n\) over \(\mathbb F_5\). For large positive
\(B\), add bounded integer corrections to the lower
coefficients of \(\prod_{j=1}^n(t-jB)\) to realise this
reduction. After substituting \(t=Bu\) and dividing by
\(B^n\) the polynomials converge to \(\prod_{j=1}^n(u-j)\),
whose simple real roots persist. Irreducibility and
separability of the reduction give the required field.

\subsection{Descending the square of an ordinate}

\begin{lemma}\label{lem:circle71}
Under the first two conditions, suppose
\[
         x^2+D y^2=1,\qquad x,y\in\mathcal O_k[S^{-1}].
\]
If \(y\in q\mathcal O_k[S^{-1}]\) for a rational prime
\(q>2\) outside \(S\), then \(y^2\in\Q\).
The assertion also holds for infinite \(S\).
For finite \(S\) there is an effective positive integer \(C\)
depending only on \(S\) such that imposing also
\(y\in C\mathcal O_k[S^{-1}]\) gives \(x,y\in R_S\).
\end{lemma}
\begin{proof}
Put \(\theta=\sqrt{-D}\) and \(\gamma=x+\theta y\).
Take a normal closure containing \(k\) and \(\theta\).
Each embedding of \(k\) extends to an automorphism \(\sigma\)
fixing \(\theta\), since \(k\) is real. We claim that
\(\sigma\gamma/\gamma\) is a unit.

Outside \(S\) this follows from \(\gamma^{-1}=x-\theta y\).
At a prime over \(p\in S\) where \(-D\) is nonsquare in all
the indicated completions, every local extension by \(\theta\)
is quadratic. The involution preserves its valuation, so the
norm-one element has order zero. This also holds for the
conjugate fields. In the other case fix a place of the normal
closure over \(p\). At this place \(\theta\) is one specific
root in \(\Q_p\). The maps induced by the identity and by
\(\sigma\) on \(k\) give the same normalised absolute value
because the prime of \(k\) is unique. They remain isometric
after completing, and both use that same root of \(-D\).
Thus the two values of \(x+\theta y\) have the same absolute
value, proving the claim.

At every complex embedding the quotient has modulus one.
Furthermore \(\gamma^2\equiv1\bmod q\) at all primes over
\(q\), by \(q\mid y\), and likewise for its conjugates.
Hence
\[
           \frac{(\sigma\gamma/\gamma)^2-1}{q}
\]
is an algebraic integer, of modulus at most \(2/q<1\)
at every embedding. Its norm forces it to vanish.
Thus \(\sigma\gamma=\pm\gamma\), and comparison in
the basis \(1,\theta\) over the totally real normal closure
of \(k\) gives the same sign on \(x\) and \(y\).

For finite \(S\), for each squarefree \(A>1\) supported on
\(S\) choose an odd prime \(q_A\) outside \(S\) where \(A\)
is a quadratic nonresidue. Such primes exist by quadratic
reciprocity and Dirichlet's theorem. Use the product of these
primes for \(C\). We have \(x\ne0\) by the congruence at \(q\).
If \(x\) is irrational then \(x^2=A u^2\) with \(A>1\)
a positive squarefree integer and \(u\in\Q^\times\).
Since \(y/x\in\Q\), write \(y^2=A v^2\) with \(v\in\Q\).
An ordinary prime dividing \(A\) outside \(S\) would divide
both \(x^2\) and \(y^2\) in \(R_S\), by the parity of their
finite orders. This contradicts \(x^2+D y^2=1\).
Consequently \(A\) is supported on \(S\). But
\(x^2\equiv1\bmod q_A\) then contradicts the choice of \(q_A\).
Thus \(x\) and \(y\) are rational.
\end{proof}

\subsection{Choosing the two ordinates}

There is a nontorsion element
\(\lambda\in\Z[1/p_0][\theta]\) of norm one.
In \(\Q(\theta)\) write \((p_0)=\mathfrak p\bar{\mathfrak p}\).
By finiteness of the ideal class group, a positive power of
\(\mathfrak p\) has a generator \(a\). The quotient \(a/\bar a\)
has nonzero order at \(\mathfrak p\), norm one and is a unit
away from \(p_0\). Raise it to a further positive power
congruent to one modulo the prime-to-\(p_0\) part of the
index of \(\Z[\theta]\) in the maximal order, using the
finite unit group of this quotient ring. This puts it in the
stated order after localisation.

Write \(\lambda^n=T_n+\theta Y_n\). For any nonzero
\(M\in R_S\) one can choose \(n>0\) with \(Y=Y_n\)
a multiple of \(M\) and of two in \(R_S\), by reducing
\(\lambda\) modulo a common multiple of their numerator
ideals. The element has an inverse in the same order and
the quotient is finite. There is no vanishing ordinate for
positive \(n\). For \(b\ge1\) and positive odd \(j\), the
values
\[
                  Q_j=Y_{nj}/Y
\]
run through all odd residue classes modulo \(Y^b R_S\).
If two is inverted there is no parity restriction.
Indeed these are elements of \(R_S\) by binomial expansion.
At each \(p\notin S\) dividing \(Y\), the value \(T_n\)
is a unit and \(v_p(Q_u)=v_p(u)\) for every \(u>0\).
The first term is \(u T_n^{u-1}\), and every further term
indexed by \(2i+1\), \(i\ge1\), has order at least
\(v_p(u)-v_p(2i+1)+2i>v_p(u)\). The identity
\[
                  Q_{j+2u}-Q_j=2T_{n(j+u)}Q_u
\]
therefore preserves the order of each difference of odd
indices. Reduction gives a permutation, exactly as in
Lemma~19.2 of~\cite{Full56}. This calculation is valid also
for infinite \(S\) because the ideals in question have
finite support. Whenever \(M\in\Z\), the same choices
can be made using only the prime \(p_0\) as denominator.

\subsection{The certificate}

In a finite layer \(k\), use absolute logarithmic height
\(h_0\). For \(M\ne0\) in \(\mathcal O_k[S^{-1}]\) put
\[
 \mu_S(M)=\frac1{[k:\Q]}\sum_{\mathfrak p\nmid S}
           v_{\mathfrak p}(M)\log\mathrm N\mathfrak p .
\]
The sum uses integer-normalised valuations away from \(S\).
We first work with \(\mathbf z\in\mathcal O_k[S^{-1}]^m\).
We use a nonzero \(M\in\mathcal O_k[S^{-1}]\) divisible by
a fixed prime \(q>3\) outside \(S\), with
\begin{equation}\label{eq:heightfields71}
       \mu_S(M)>\log2+2\max_i h_0(z_i).
\end{equation}
For finite \(S\), put \(P_S=\prod_{p\in S}p\) and take
\[
      q>4P_S^m,\qquad M=qC\prod_i(1+P_S z_i^{2\ell}),
\]
with \(C\) from Lemma~\ref{lem:circle71}. At a place over \(p\in S\) of ramification index \(e_p\),
the second term in a factor has order
\(e_p+2\ell v_{\mathfrak p}(z_i)\ne0\) if nonzero.
Hence the absolute value of that factor, with
\(|p|_p=p^{-1}\), is at least
\(p^{-1}\max(1,|z_i|_p)^{2\ell}\). At each real embedding
the bound holds without the loss \(p^{-1}\).
Summing over these places proves~\eqref{eq:heightfields71} by the
product formula.

We allow the additional requirement \(w/d\in\mathcal O_k[S^{-1}]\)
for \(w\) in this ring and nonzero \(d\in\Z\).
Choose \(c_1,c_2>1\) relatively prime to one another and
to \(d\), each divisible by a prime outside \(S\). Write
\[
                G(X)=(1+c_1X)(1+c_2X).
\]
For finite \(S\) the choices
\(c_1=1+(P_S d)^2,\ c_2=1+(P_S d c_1)^2\)
are polynomial in \(d\).
With three unknowns \(V,X,r\) form
\[
 \begin{aligned}
 Y&=M V,&H&=Y^2,\\
 b&=1+2\sum_{i=1}^{m} z_iH^i-2XH^{m+1},&
 U&=4(1-DY^2),\\
 W&=1-DY^2b^2,& S_0&=d^2 Y,\\
 T_0&=d^2G(X+w/d),&
 Z_0&=S_0(r-\mathcal L w)-T_0 ,
 \end{aligned}
\]
where \(\mathcal L\) is an integral translation in the
localised ring. Use the single equation
\begin{equation}\label{eq:circle71}
       Z_0^4-2(U+W)S_0^2Z_0^2+(U-W)^2S_0^4=0.
\end{equation}
For part (i) use \(w=\mathcal L=0,\ d=1\).

If \(Y=0\), the equation gives \(dX+w=-d/c_i\),
impossible outside \(S\). Also \(U-W\equiv3\bmod q\),
so \(u=Z_0/S_0\) is nonzero and integral outside \(S\)
by the monic quartic. Thus \(G(X+w/d)/Y\) is integral
outside \(S\), forcing the same for \(w/d\). Indeed at
any pole outside \(S\) both linear factors of \(G\)
would have a pole. We have
\[
 \left(\frac{u+(U-W)/u}{2}\right)^2=U,\qquad
 \left(\frac{u-(U-W)/u}{2}\right)^2=W.
\]
The first square root divided by two and the second square
root are integral outside \(S\) since their squares are.
Apply Lemma~\ref{lem:circle71} to the ordinates \(Y,Yb\).
We get \(H,b^2\in\Q\). As \(b\equiv1\bmod q\), any
two conjugates of \(b\) coincide. Opposite signs would
give \(2\equiv0\bmod q\). Thus \(b\in\Q\).

Let \(\sigma\) be an embedding into the normal closure
of \(k\). Subtract the expressions for \(b\), divide
by \(2H\), and obtain
\[
       \sum_i(z_i-\sigma z_i)H^{i-1}=(X-\sigma X)H^m.
\]
The normalised sum \(\mu_S\) is unchanged on extending
the field. If \(z_1-\sigma z_1\ne0\), its height is at
least \(\mu_S(H)\ge 2\mu_S(M)\) by divisibility, but at
most \(2h_0(z_1)+\log2\). This contradicts~\eqref{eq:heightfields71}.
Successive divisions by \(H\) give the remaining equalities.
Hence \(\mathbf z\in R_S^m\).
For finite \(S\), the extra factor \(C\) forces both
ordinates and both abscissae to be rational. This gives
\(u\in\Q\) by the square root identities. Also \(b\) and
the digits recover \(X\in\Q\) since \(H\ne0\). Therefore
\(V\) and \(r\) are rational whenever \(M,w,\mathcal L\)
are rational, as will be the case after the descent.

Conversely suppose \(\mathbf z,M,w/d,\mathcal L w\) belong
to their indicated rational localisations. Take \(Y=Y_n\)
as above and set \(V=Y/M\). By the Chinese remainder theorem
choose \(X_0\in R_S\) with \(G(X_0+w/d)\equiv0\bmod Y\),
using at each prime the factor with unit slope.
Choose a positive odd \(j\) with
\[
 Q_j\equiv1+2\sum_i z_iH^i-2X_0H^{m+1}
                                \pmod{Y^{2m+4}R_S}.
\]
Since \(Y\) is divisible by two in \(R_S\), this gives
\(b=Q_j\) for an \(X\in R_S\) congruent to \(X_0\bmod Y\).
Thus \(U=(2T_n)^2\), \(W=T_{nj}^2\), and
\[
           r=\mathcal L w+G(X+w/d)/Y+2T_n+T_{nj}
\]
is a witness. If the rational data in this paragraph
are integral, the construction takes place in
\(\Z[1/p_0]\) by imposing the congruences also at the
other inverted primes. This proves part (i).

\section{Passing to ordinary integers}

For a finite nonempty set \(S\) of rational primes write
\(R_S=\Z[S^{-1}]\). Enlarge \(S\), if necessary, to a finite set
\(T\) of even cardinality by adding one prime. Put
\[
 p_*=\prod_{p\in S}p,\qquad B_*=\prod_{p\in T}p^2 .
\]
Choose a positive integer \(C_*\) that is a nonsquare unit at every
prime of \(T\), by choosing nonsquare residues at odd primes and
\(5\bmod8\) at two when needed. For \(z=(z_1,\ldots,z_m)\) put
\[
 g_m(z)=\sum_{i=1}^m p_*^{i-1} z_i^{2m},\qquad
 W(z)=C_*+B_*^2 g_m(z)^8.
\]

\begin{lemma}\label{lem:quat}
There exists a nondegenerate integral ternary quadratic form \(Q\)
with nonzero last square coefficient such that
\begin{enumerate}
\item for \(z\in\Z^m\), \(W(z)\) is represented by \(Q\) over \(\Z\),
\item for \(z\in\Q^m\), if \(W(z)\) is represented by \(Q\) over
\(\Q\), all \(z_i\) are integral at the primes of \(S\).
\end{enumerate}
\end{lemma}
\begin{proof}
Use the indefinite quaternion algebra over \(\Q\) ramified exactly
at \(T\), and a fixed maximal order. On the trace-zero sublattice,
of rank three, use the negative reduced norm. In an integral basis
this gives \(Q\), with integral coefficients by polarisation, and
an element \(\xi\) there satisfies \(\xi^2=Q(\xi)\).
The quadratic space is nondegenerate, and has no rational isotropic
line since the algebra is a division algebra.

We recall the classical inputs~\cite[Chapters 14, 23 and 28]{Voight}.
The even ramification set specifies the algebra. A quadratic field
embeds exactly when none of the ramified places split in it. All
maximal orders in an indefinite rational quaternion algebra are
conjugate. In particular for any positive integer \(w\) nonsquare
in every \(\Q_p\) with \(p\in T\), an embedding of \(\Q(\sqrt w)\)
gives a trace-zero element with square \(w\). It can be put in our
fixed maximal order. Indeed the image of \(\Z[\sqrt w]\) stabilises
a full lattice in the algebra by taking its product with any full
lattice. The left order of this stable lattice is contained in a
maximal order. Conjugate that order to the chosen one.
For integer \(z\), \(W(z)\) is congruent to \(C_*\) modulo \(p^4\)
at every \(p\in T\), so this applies.

Conversely if \(p\in S\) and some entry has negative valuation,
the nonzero summands of \(g_m\) have distinct valuations modulo
\(2m\), so \(v_p(g_m)<0\). Therefore
\[
 W(z)=(B_*g_m^4)^2\left(1+\frac{C_*}{B_*^2g_m^8}\right)
\]
is a nonzero square in \(\Q_p\), since the fraction in parentheses
after the one has valuation at least four. A trace-zero element of
the local division algebra cannot have such a square. Indeed if
\(\xi^2=a^2\), \(a\in\Q_p^\times\), then
\((\xi-a)(\xi+a)=0\), so \(\xi=\pm a\), of nonzero trace.
\end{proof}

\subsection{Saving the final coordinate}

We record the elimination in a form that also handles the
definition of the ordinary integers. Suppose the last
coordinate \(t\) of an equation has positive degree \(n\)
and leading coefficient \(d\ne0\) depending only on
ordinary integer parameters. Write this equation as
\(dt^n+\sum_{i<n}p_i t^i=0\), with polynomial coefficients
in the parameters and remaining entries. Replace it by
the monic equation
\[
            w^n+\sum_{i<n}d^{n-1-i}p_iw^i=0,\qquad w=dt.
\]
In the list of digits include \(w\) and every other
entry to be made rational. In particular these include
the free arguments of part (ii). We use \(M\) independent
of \(w\). In the preceding product omit \(w\), include
the integer parameters, increase \(q\) according to
the resulting length, and take a sufficiently large
positive power. The monic root height bound gives
\(h_0(w)\ll1+\sum_i h_0(x_i)\), summing over the
entries of this shorter list. Thus~\eqref{eq:heightfields71}
still holds with \(w\) among the digits once \(w\)
lies in the given layer.

Take the resultant in \(w\) of the monic equation and
\eqref{eq:circle71}. As in Theorem~388.2 of~\cite{Full56},
one needs to exclude a common root outside \(k\).
Here are details allowing unbounded degrees of \(k\).
In the next calculation let \(\mathbf x\) consist of
all remaining arguments and variables except \(r\),
including \(V,X\). If its length is \(s\), take
\(h=2\ell^a\) with \(\ell^a>s\), an integer
\(J>4P_S^{2s}\) coprime to \(P_S\), and put
\[
              \mathcal L=\left(J+\sum_{i=1}^sP_S^i x_i^h\right)^{k'},
\]
where the exponent denotes a positive integer chosen below.
At every place over \(p\in S\), the orders of the nonzero
terms in parentheses are distinct modulo \(\ell^a\),
since the ramification index is prime to \(\ell\).
Thus the local absolute value is at least
\(p^{-s}\max(1,\|\mathbf x\|_p)^h\). At infinity the
lower bound is \(J^{1/2}\max(1,\|\mathbf x\|_\infty)^{h/2}\).
For \(\mathcal H\) the height of \([1:\mathbf x]\) this
gives \(h_0(\mathcal L)\ge k'(\log2+\mathcal H)\).

Any common root is integral outside \(S\) in its own field.
This rules out \(Y=0\) as before. Thus
\(r-\mathcal L w=T_0/S_0\pm\sqrt U\pm\sqrt W\).
The right side and \(w\) have heights at most
\(c(1+\mathcal H)\), with \(c\) effective and independent
of \(k'\), by the monic bound and the height inequalities
for the indicated rational expressions. A conjugate
\(w'\ne w\) over \(k\) would give
\(h_0(\mathcal L)\le4c(1+\mathcal H)+2\log2\) by
subtraction and division by \(w'-w\). Choose \(k'\)
to contradict this inequality. Therefore the resultant
recovers a root in \(k\), and the certificate forces
all digits and \(w/d\) into \(R_S\). Now \(M\) is rational,
so \(V=Y/M\) is rational. Then so are \(\mathcal L\)
and \(r\), showing rationality of every witness. The forward
argument above applies whenever the original equation
has ordinary integer witnesses and ordinary integer
arguments.

For part (ii) take the ternary form and value \(W(\mathbf z)\)
of Lemma~\ref{lem:quat}. Represent that value by the form,
taking the last variable of the form for \(t\).
Its square coefficient is a nonzero integer.
After elimination the witnesses are two form variables
and \(V,X,r\). In reverse the variables and
\(\mathbf z\) are rational and integral outside \(S\),
so Lemma~\ref{lem:quat} forces \(\mathbf z\in\Z^m\).
That lemma supplies the ordinary integer witnesses
for the forward construction.

For part (iii) start from Theorem~315.3 of~\cite{Full56}.
As in Theorem~388.2 of~\cite{Full56}, pad the enumerable set
with codes \((e+j)^2+e\), use a unimodular direction
off the top form in the five witnesses, and then fix
\(j\) large enough to avoid all integer roots of the
nonzero leading coefficient. One may first multiply
by one plus a witness square to ensure positive degree.
There remain four source coordinates and \(V,X,r\).
The five-variable theorem identifies the original
\(R_S\)-solutions with integer solutions and proves
the equivalence. In particular the four retained coordinates
are integers, since the change of direction is unimodular.
All the arguments concern finite tuples, proving the assertions
over the union as well.

\subsection{One polynomial for many infinite sets of primes}

Let \(l\) be any odd prime and \(K^{(l)}\) the cyclotomic
\(\Z_l\)-extension of \(\Q\). Thus its layer of degree
\(l^j\) is the subfield of this degree in
\(\Q(\zeta_{l^{j+1}})\). Fix \(a\ge2\). Write
\(\mathcal P_{l,a}\) for the odd primes \(p\ne l\)
such that
\[
 p\not\equiv1\bmod 2^{a+1},\qquad
 p\equiv3\bmod4\quad\text{or}\quad
                    p^{l-1}\not\equiv1\bmod l^2 .
\]
The first condition is imposed in either case. Choose
\(p_0\) in this set congruent to one modulo four.
Such primes exist by Dirichlet's theorem.

\begin{corollary}\label{cor:dense71}
For fixed \(m,a\) a single integer polynomial with three
witnesses defines \(R_S^m\) in \(A_S(K^{(l)})^m\) for
every odd prime \(l\) and every
\(p_0\in S\subseteq\mathcal P_{l,a}\) as above.
The density of \(\mathcal P_{l,a}\) among all primes is
\[
                 1-\frac{1}{2l}-2^{-a}(1-1/l).
\]
\end{corollary}
\begin{proof}
Use \(D=1\). At a prime three modulo four, \(-1\) stays
nonsquare since the residue degrees are odd. The other
allowed primes are inert in every layer, by lifting the
order from \(l^2\). Indeed the \(l\)-part of the order
modulo \(l^{j+1}\) is \(l^j\) by successive \(l\)-th
powers. The first two conditions therefore hold.

Use the part (i) construction with
\(M=q\prod_i(1+z_i^{2^a})\) and with \(q>3,c_1,c_2\)
distinct primes congruent to one modulo \(2^{a+1}\).
The proof of~\eqref{eq:heightfields71} is as in
Section~388 of~\cite{Full56}. At each inverted prime
the residue degree is odd and there is no residue unit
of order \(2^{a+1}\), so no loss is needed there.
The formula does not use \(\lambda\) or \(p_0\) as a
coefficient. No factor \(C\) is needed here. Every finite
layer has odd degree, so square roots in it of rational
numbers must be rational. Thus every solution again has
rational coordinates. Finally the prime number theorem in
progressions gives density \(1/2\) for the first
residue class modulo four and
\((1/2-2^{-a})(1-1/l)\) for the remaining primes,
by the Chinese remainder theorem.
\end{proof}

For example, in the real cyclotomic \(\Z_3\)-extension
take \(a=2,\ p_0=5\). In \(\Q(\sqrt{-1})\) the element
\((3+4\sqrt{-1})/5\) has cube
\((-117+44\sqrt{-1})/125\).
The script \path{checks/check_fields71.py} checks the
local permutations at the primes of \(44\) and the density
calculation by finite residue enumeration. It also checks
\eqref{eq:circle71} over \(\Z[1/5]\) for the sixth power
of the same element. In this last check take a single digit
\(z_1=0\), \(M=33\), \(w=2131\), \(d=1\), \(X=\mathcal L=0\).
Here three detects the nonsquare five, and \(q=11\)
suffices for~\eqref{eq:heightfields71} at this particular digit.
The computed \(V=-312/15625\) and
\(r=-47318614257777241/15625\) give zero residual.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}